\documentclass[11pt,a4paper]{article}
\usepackage[margin=2.6cm]{geometry}
\usepackage[T1]{fontenc}\usepackage[utf8]{inputenc}\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs,microtype,xcolor,enumitem}
\usepackage[colorlinks,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}{Lemma}[section]\newtheorem{prop}[lemma]{Proposition}\newtheorem{cor}[lemma]{Corollary}
\theoremstyle{definition}\newtheorem{defn}[lemma]{Definition}\newtheorem*{rem}{Remark}
\newcommand{\R}{\mathbb R}\newcommand{\N}{\mathbb N}\newcommand{\eps}{\varepsilon}\newcommand{\HE}{\textnormal{HE}}
\newcommand{\rp}{r_{+}}\newcommand{\rmi}{r_{-}}\newcommand{\Rp}{R_{+}}\newcommand{\Rm}{R_{-}}
\newcommand{\En}{\mathcal E}
\newcommand{\vs}{v_{\mathrm s}}\newcommand{\vc}{v_{\mathrm c}}
\newcommand{\Sz}{\Sigma^0}\newcommand{\Pz}{\Pi^0}
\setlist{itemsep=2pt,topsep=3pt}
\title{\bfseries Undecidability of escape\\ in the three-body problem}
\author{Tim Kmecl\\ \normalsize Faculty of Mathematics and Physics, University of Ljubljana, 1000 Ljubljana, Slovenia\\ \normalsize \href{mailto:tim@kmecl.eu}{tim@kmecl.eu}. Preprint, 5 January 2027. Not peer reviewed.}
\date{}
\begin{document}\maketitle
\begin{abstract}\noindent
We prove that no algorithm decides, for all real initial data, whether a body escapes in the Newtonian three-body problem with positive masses. This already holds for a light planet on the axis of a double star with equal components, when only its launch speed varies. It holds even if the algorithm computes with exact real numbers, tests them for equality, evaluates any real-analytic functions and may ask for the exact state of the system at any finite time. Ordinary computers can only read the speed to any requested accuracy. For them, hyperbolic escape (with positive limiting speed) is exactly as hard as the halting problem, even if it is known in advance that the planet either stays within a fixed distance for ever or leaves with at least a fixed speed. Boundedness is $\Sigma^0_2$-complete and oscillation is $\Pi^0_2$-complete. We first treat a planet of zero mass (the Sitnikov problem), for every eccentricity $0<e<1$ of the stars' orbit. The same argument then covers every sufficiently small positive mass, because conservation of energy and angular momentum prevents the disturbances of the stars from adding up. A short computer-assisted proof makes the masses explicit. For $e=\frac12$ the planet may have up to $\frac1{500}$ of the total mass of the stars. The proof is elementary and needs neither hyperbolicity nor transversality of invariant manifolds. It uses reversibility, the intermediate value theorem and the fact that a planet launched at a certain speed escapes if the stars are separating and returns if they are approaching. For rational launch speeds the question remains open.
\end{abstract}

\section{Introduction}
For two bodies that attract each other by Newton's law, the sign of the energy decides whether they separate for ever. With a third body, however, energy can pass back and forth between the bodies, and no such criterion is known. Since Poincar\'e \cite{poincare} it has been known that the motion can be very complicated. Which final motions are possible has been studied since Chazy's classification a century ago \cite{chazy}. Sundman's convergent series gives the state of three bodies at every time, provided that their total angular momentum is not zero \cite{sundman}, but it does not tell whether a body will eventually escape. We prove that no algorithm can serve as such a criterion for all real initial data.

This already holds for a family of initial data with one real parameter. Two stars of equal mass move symmetrically about a fixed axis, a light planet moves on this axis, and only its launch speed varies. We prove undecidability for idealised machines that compute with exact real numbers (Theorem~\ref{thm:A}) and for ordinary computers that read the launch speed to any requested accuracy (Theorem~\ref{thm:B}). Both results hold for a planet of mass zero, which is the Sitnikov problem, and for planets of small positive mass (Theorem~\ref{thm:C}).

Undecidability limits prediction in a different way than chaos does. Because a small error in the initial state of a chaotic system grows quickly, a prediction from imprecise data fails after some time. But some method might still tell the fate of the system from the exact initial state, or from as many digits of it as it requests. Undecidability means that no such method exists.

To our knowledge, the undecidability for exact machines is new, and so are the exact complexity and the fixed gap for ordinary computers, the explicit positive masses and the elementary proof. For $\mu=0$ this proof works for every eccentricity $0<e<1$ of the stars' orbit.

\subsection{Relation to earlier work}
Undecidability in continuous dynamics goes back to Moore's generalized shifts \cite{moore}, and in classical mechanics to da Costa and Doria \cite{dacosta}. Both use systems built for the purpose, whereas here the only force is Newtonian gravity. For undecidability in physics in general see the review \cite{review}. Moore already found it plausible in 1990 that the three-body problem has a similar level of complexity \cite{moore}. Wolfram wrote in 2002 that he strongly suspected undecidability, ``with appropriate definitions'', of whether a body escapes in the three-body problem \cite{wolfram}. Schiff and Siegelmann discussed the question in an unpublished 1995 preprint, on the basis of a conjecture \cite{schiff}. Miranda and Ramos, who proved that planar billiards are Turing complete, raised the possibility of undecidable escape in celestial mechanics \cite{miranda}. Whether $n$ bodies can simulate a universal computer under Newtonian gravity was listed as an open problem in 2025 \cite{gmp}. Smith sketched how to encode the halting problem in motions that reach infinity in finite time \cite{smith}, and a recent preprint obtains a universal halting probability from six bodies \cite{openai}. Doron-Arad and Mossel proved that predicting three bodies at a given \emph{finite} time is PSPACE-hard \cite{doron}. We ask about all future time, and show that escape is undecidable already for three bodies under gravity alone. Our proof does not simulate a universal computer (Section~\ref{sec:sim}).

For real inputs given by approximations, some form of undecidability is easy to obtain, because equality of reals is already undecidable \cite{parker}. Vasiliev and Pavlov use this to show that collisions cannot be recognised \cite{vasiliev}. Theorem~\ref{thm:A} does not depend on this, because its machines can test equality. In Theorem~\ref{thm:B} the two outcomes are separated by a fixed gap. For two bodies such a gap makes escape decidable, but for three bodies it does not. Boundedness and oscillation are moreover harder than any test of equality. The argument for exact machines is in the spirit of Blum and Smale's for the Mandelbrot set \cite{blumsmale}.

The coding of orbits by excursion lengths goes back to Alekseev. After Sitnikov had found the first oscillatory motions \cite{sitnikov}, Alekseev proved for all sufficiently small $e>0$ that every sequence of sufficiently large integers occurs \cite{capture,quasi}, and Moser gave a simpler proof \cite{moser}. Later texts state the result for a wider range of $e$ \cite{dissertation,alekseev,dvorak,knill}. We have found no proof beyond small $e$, although we have not seen Alekseev's dissertation itself. Hence Proposition~\ref{prop:code} for $\mu=0$ is known for small $e$ and has been stated without that restriction.

Gorodetski and Kaloshin study the size of the oscillatory set. For generic $e$ in an open set of eccentricities accumulating at $0$ it has full Hausdorff dimension \cite{gk}. Garrido and Mart\'in approximate arbitrary symplectic embeddings of a disc by return maps of restricted $(n+1)$-body problems \cite{gm}. 

\subsection{Outline}
Section~\ref{sec:results} states the results and explains the idea of the proof. Section~\ref{sec:fates} treats zero mass and ends with a list (F1)--(F6) of properties of the return map. Section~\ref{sec:cross} and the proofs of undecidability in Sections~\ref{sec:exact} and~\ref{sec:compile} use only this list. Section~\ref{sec:mass} verifies it for small positive masses and Section~\ref{sec:explicit} for explicit ones. Section~\ref{sec:sim} discusses the relation to simulation, and Section~\ref{sec:status} the scope of the results and open questions. Section~\ref{sec:check} describes what has been checked by computer. The appendix contains the numerical estimates.

\section{Setting and results}\label{sec:results}
\subsection{The setting}
Two stars of mass $\frac12$ move symmetrically about a fixed axis, and a planet of mass $\mu\ge0$ moves on this axis. The gravitational constant is $1$. For $\mu=0$ the stars follow Kepler ellipses of some eccentricity $e$, and this is the \emph{Sitnikov problem}. For $\mu>0$ it is a symmetric solution of the full three-body problem. As $t\to+\infty$ the planet has one of four fates (Chazy's classification \cite{chazy}, restricted to this case).
\begin{itemize}
\item \textbf{HE} (hyperbolic escape) means that it leaves with positive limiting speed.
\item \textbf{PE} (parabolic escape) means that it leaves with limiting speed $0$, which is the borderline case.
\item \textbf{B} (bounded) means that it returns to the centre for ever and stays bounded.
\item \textbf{OS} (oscillatory) means that it returns for ever, but the heights of its excursions are unbounded. An \emph{excursion} is the flight between two successive passages through the centre.
\end{itemize}

Fix $0<e<1$. At time $0$ the stars have the positions and velocities of the Kepler motion with eccentricity $e$ and semi-major axis $1$ (of the relative orbit) at the moment when they are at their mean separation and moving apart. The planet starts at the centre with speed $v>0$ relative to the midpoint of the stars.

\subsection{Exact machines}
\begin{defn}\label{def:machine} An \emph{analytic machine} is a program whose registers hold exact real numbers. In one step it can load any real constant, apply to registers a real-analytic function $g:\Omega\to\R$, where $\Omega\subset\R^k$ is open, or branch on whether a register is $>0$, $=0$ or $<0$. The step never finishes if $g$ is applied outside $\Omega$. Machines that use only $+,-,\times,\div$ are the Blum--Shub--Smale machines \cite{bss,bcss}. We also give the machine, as a primitive, the function $(v,T)\mapsto$ exact state of the three bodies at time $T$. A set is \emph{semi-decidable} if it is the set of inputs on which some machine halts, and \emph{decidable} if it and its complement are semi-decidable.
\end{defn}

For two bodies such a machine decides escape with one sign test on the energy, but for three bodies no analytic machine can decide it.

\begin{theorem}[exact arithmetic]\label{thm:A} Let $0<e<1$ and $\mu=0$. None of the following sets of launch speeds is semi-decidable by an analytic machine:
\begin{gather*} \{v:\text{the planet does not escape}\},\qquad \{v:\text{it returns for ever}\},\\ \{v:\text{the motion is bounded}\},\qquad \{v:\text{the motion is oscillatory}\}. \end{gather*}
(It does not matter whether the borderline case PE counts as escape.) In particular no analytic machine decides, for every $v$, whether the planet escapes.
\end{theorem}

\subsection{Ordinary computers}
\begin{theorem}[ordinary computers]\label{thm:B} Let $e\in(0,1)$ be computable and $\mu=0$. Let the input be a program that is promised to compute some real $v>0$ to any requested accuracy. The table gives the exact difficulty of the question ``is the motion of type X?''
\begin{center}\begin{tabular}{lll}\toprule type X & complexity & meaning\\ \midrule
hyperbolic escape & $\Sigma^0_1$-complete & as hard as the halting problem\\
bounded & $\Sigma^0_2$-complete & strictly harder\\
oscillatory & $\Pi^0_2$-complete & strictly harder\\ \bottomrule\end{tabular}\end{center}
Moreover there are constants $Z,c>0$ and a computable map $M\mapsto v_M$ from Turing machines to launch speeds with the following property. If $M$ halts, the planet escapes with limiting speed at least $c$, and if $M$ runs for ever, the planet stays within height $Z$ for ever.
\end{theorem}

The promise is needed because ``this program computes a real number'' is itself a $\Pi^0_2$-complete property. The table classifies the valid inputs only, so ``in $\Sigma^0_n$'' means that there is a $\Sigma^0_n$ set of programs whose valid members are exactly the valid inputs with motion of type X, and ``hard'' means that the reduction produces only valid inputs. The same convention applies to $\Pi^0_n$. We do not classify parabolic escape, the borderline case, here.

\subsection{Positive masses}
\begin{theorem}[three positive masses]\label{thm:C} \begin{enumerate}[label=\textup{(\alph*)}]
\item For every $0<e<1$ there is $\mu_0(e)>0$ such that for $0<\mu\le\mu_0(e)$ Theorems~\ref{thm:A} and~\ref{thm:B} hold for launch speeds $v$ with $2(1+\mu)\le v^2\le4(1+\mu)$. In Theorem~\ref{thm:B} both $e$ and $\mu$ have to be computable.
\item \textup{(Computer-assisted.)} The following values are allowed:
\begin{center}\begin{tabular}{lcccc}\toprule eccentricity & $e=\frac12$ & $\frac15\le e\le\frac45$ & $\frac1{10}\le e\le\frac9{10}$ & $\frac1{20}\le e\le\frac{19}{20}$\\ \midrule
planet mass $\mu$ up to & $\frac1{500}$ & $\frac1{1000}$ & $\frac1{2000}$ & $\frac1{5000}$\\ \bottomrule\end{tabular}\end{center}
\end{enumerate}\end{theorem}
For comparison, the mass of Jupiter is slightly less than $\frac1{1000}$ of the mass of the Sun. Undecidability on an interval of speeds implies undecidability on every larger set of inputs.

\begin{cor}\label{cor:full} Consider three bodies with masses $500,500,1$, initial positions $(-3,4,0)$, $(3,-4,0)$, $(0,0,0)$ and initial velocities $(-5,0,0)$, $(5,0,0)$, $(0,0,v)$. No algorithm decides for every real $v$ with $14\le v\le21$ whether one of the bodies escapes. This holds for analytic machines, which are given $v$ exactly, and for Turing machines, which are given a program that computes $v$ to any accuracy. In particular no such algorithm decides escape from arbitrary real masses, positions and velocities, even if all three masses are positive.\end{cor}
\begin{proof} Divide masses by $1000$, lengths by $10$ and velocities by $10$. Times do not change, and solutions are mapped to solutions. The launches become those of Theorem~\ref{thm:C}(b) for $e=\frac35$ and $\mu=\frac1{1000}$, with $v$ in $[14,21]$ covering the interval $200.2\le v^2\le400.4$ that the theorem needs. In these motions the stars stay bound to each other, so only the planet can escape.\end{proof}

The launch from the centre is not essential. For $\mu=0$ the same method applies to launches from any height, to the eccentricity as input, and to the capture of a planet that arrives from infinity (Proposition~\ref{prop:inputs}). All theorems are about real launch speeds and do not carry over to fractions, for which the question is open (Section~\ref{sec:status}). Close encounters play no part, because all distances between the bodies stay above a positive constant. The difficulty comes from long excursions, after which the phase of the stars at the planet's return depends very sensitively on the launch speed.

\begin{figure}[t]\centering\includegraphics{fig_launches.pdf}
\caption{The mechanism, for $e=\frac12$ and $\mu=0$ (numerical). Two launches with the same speed $2$ and the stars at the same distance $r=\frac12$. \textbf{a}, The stars separate after one launch (solid) and approach after the other (dashed). \textbf{b}, The first planet escapes. The second returns after about $2.5$ stellar periods (dot).}\label{fig:two}\end{figure}

\subsection{Idea of the proof}
The planet gains energy while the stars separate and loses it while they approach, and the exchange is strongest just after launch. As a result, at a certain \emph{critical speed} the planet escapes if the stars are separating, at a phase that we call $t_0$, and returns if they are approaching, at phase $-t_0$ (Figure~\ref{fig:two}).

\begin{figure}[t]\centering\includegraphics{fig_reversal.pdf}
\caption{Reversing a long excursion, for $e=\frac12$ and $\mu=0$ (numerical). \textbf{a}, The planet returns after six stellar periods, at phase $t_0$, while the stars are separating (solid, below). \textbf{b}, The same excursion run backwards is a launch with the arrival speed at phase $-t_0$, while the stars are approaching (dashed, below). A launch at the critical speed from this phase returns after about $2.5$ periods. Since the reversed planet stays away longer, it is faster, and so it escapes in \textbf{a}.}\label{fig:reversal}\end{figure}

Now let a planet come back from a very long excursion, and imagine this excursion run backwards, like a film. Newton's laws allow the reversed motion as well. It is a launch with the speed that the planet had on arrival, and its excursion is just as long. Stars that separate in the original motion approach each other in the reversed one, so an arrival at phase $t_0$ becomes a launch at phase $-t_0$ (Figure~\ref{fig:reversal}). There all launches up to the critical speed return soon. Since this one does not, the planet arrived faster than the critical speed. In the original motion it therefore passes the centre at phase $t_0$ faster than the critical speed, and escapes. In the same way, an arrival at phase $-t_0$ becomes a launch at phase $t_0$, where all launches from the critical speed upwards escape. Since this one returns, the planet arrived more slowly than the critical speed. In the original motion it passes the centre at phase $-t_0$ at this speed, and returns soon.

Raise the launch speed towards the \emph{edge of escape}, the smallest speed at which the planet does not return. The excursion becomes longer and longer, so the phase at arrival runs through all values again and again. We call each such pass a \emph{round}. In every late round some planet arrives at phase $t_0$ and escapes, and another arrives at phase $-t_0$ and returns soon. Between them lies a smaller interval of launch speeds that again leads from ``returns soon'' to the edge of escape. Repeating this gives nested intervals, one for every sequence of sufficiently large integers, with escaping speeds in each of them. Since these intervals are enough for undecidability, we do not need hyperbolicity, which is normally used to show that each sequence determines only one orbit and that the orbits persist under perturbations \cite{moser}.

For $\mu>0$ the planet disturbs the stars at every passage, possibly infinitely often. However, the total energy and the angular momentum confine the orbit of the stars to a narrow range that is the same for every excursion, so the disturbances do not accumulate.

\section{The Sitnikov problem}\label{sec:fates}
\subsection{One excursion}
In both cases, $\mu=0$ and $\mu>0$, the height $z$ of the planet above the midpoint of the stars satisfies, in a suitable time variable, an equation
\begin{equation}\label{eq:sit} \ddot z=-\frac z{\rho^3},\qquad \rho=\sqrt{z^2+r(t)^2}, \end{equation}
where $r(t)$ is the distance of each star from the midpoint. In this subsection $r$ is any piecewise continuous function with $0<\Rm\le r\le\Rp$. By the symmetry $z\to-z$ it is enough to study excursions with $z>0$.

\begin{lemma}\label{lem:basic} Let the planet start at $z=0$ with $\dot z=v>0$.
\begin{enumerate}[label=(\alph*)]
\item While $z>0$, $\dot z$ decreases. Either the planet returns to $z=0$ after a finite time $T$, with $\dot z<0$ there, or $z\to\infty$ and $\dot z\to c\ge0$.
\item It is of type \HE\ if and only if at some time $z,\dot z>0$ and $b:=\frac12\dot z^2-1/z>0$. In that case $\frac12c^2\ge b$ for the value of $b$ at that time.
\item If at some time before the first return $\dot z>0$ and $\frac12\dot z^2>(z^2+\Rm^2)^{-1/2}$, the planet is of type \HE.
\item If at some time before the first return $\frac12\dot z^2<(z^2+\Rp^2)^{-1/2}$, the planet returns.
\item If it returns, then $T\ge\pi\Rm^{3/2}$ and $|z|\le vT$, and if $|z|\le a$ on the excursion, then $T\le\pi(a^2+\Rp^2)^{3/4}$.
\end{enumerate}\end{lemma}
\begin{proof} (a) $\ddot z<0$ while $z>0$. Suppose the planet does not return. If $\dot z$ reached a value $\le0$, it would afterwards be negative and bounded away from $0$, which forces a return. So $\dot z>0$ and $z$ increases. It cannot converge, because then $\ddot z$ would stay below a negative constant. At a return $\dot z\ne0$, because otherwise $z\equiv0$.
(b) While $z,\dot z>0$ we have $\dot b=\dot z(z^{-2}-z\rho^{-3})>0$. So once $b>0$ it stays positive and increases, $\dot z$ cannot vanish, and $b\to\frac12c^2$. Conversely, if $c>0$ then $b\to\frac12c^2>0$.
(c) Let $z_1,\dot z_1$ be the values at that time. As long as $\dot z>0$ afterwards, $\frac12\dot z^2=\frac12\dot z_1^2-\int_{z_1}^z u\rho^{-3}du\ge\frac12\dot z_1^2-(z_1^2+\Rm^2)^{-1/2}>0$. So $\dot z$ cannot vanish and stays above a positive constant.
(d) If the planet never returned, then $\dot z>0$ and $\frac12\dot z_1^2=\frac12c^2+\int_{z_1}^\infty u\rho^{-3}du\ge(z_1^2+\Rp^2)^{-1/2}$.
(e) $z$ solves $\ddot z=-gz$ with $g=\rho^{-3}\le\Rm^{-3}$, and $g\ge(a^2+\Rp^2)^{-3/2}$ while $|z|\le a$. Compare with constant coefficients by Sturm's theorem. The bound for $|z|$ holds while the planet moves outwards, because $\dot z\le v$, and the maximum is reached during this time.
\end{proof}

\begin{lemma}[comparison]\label{lem:order} Let $z_1,z_2$ solve \eqref{eq:sit} with functions $r_1\ge r_2$ in place of $r$, $z_1=z_2=0$ at time $0$ and $\dot z_1(0)\ge\dot z_2(0)>0$. As long as $z_2>0$ afterwards, $z_1/z_2$ is non-decreasing and at least $1$.\end{lemma}
\begin{proof} Let first $\dot z_1(0)>\dot z_2(0)$. Put $W=\dot z_1z_2-z_1\dot z_2$, so $(z_1/z_2)'=W/z_2^2$, $W(0)=0$ and $\dot W=z_1z_2(\rho_2^{-3}-\rho_1^{-3})$, which is non-negative as long as $z_1\ge z_2>0$. Initially $z_1/z_2\to\dot z_1(0)/\dot z_2(0)>1$, and the quotient is non-decreasing up to the first time at which $z_1=z_2$. So there is no such time. The case of equal speeds follows by letting $\dot z_1(0)$ decrease to $\dot z_2(0)$.\end{proof}
Thus a planet that starts faster, or whose stars are farther away, gets farther. In particular, for the same $r$, if a launch does not return then no faster launch returns, and if it returns then every slower one returns sooner.

\subsection{Exchange of energy with the double star}
Now let $\mu=0$. The period of the stars is $2\pi$ and
\begin{equation}\label{eq:kepler} r(t)=\tfrac12(1-e\cos\psi),\qquad t=\psi-e\sin\psi, \end{equation}
where $\psi$ is the eccentric anomaly. Hence $\rmi\le r\le\rp$ with $r_\pm=\frac12(1\pm e)$, and $r(-t)=r(t)$. The function $h=\frac12\dot z^2-1/\rho$ is the energy that the planet would have if the stars stood still. Differentiating,
\begin{equation}\label{eq:h} \dot h=\frac{r\dot r}{\rho^3}. \end{equation}
The planet therefore gains energy while the stars move apart and loses it while they approach. At $\psi=\pm\pi/2$ the stars are at their mean separation, $r=\frac12$, and the speed that makes $h=0$ is exactly $2$.

\begin{prop}\label{prop:two} Let $0<e<1$ and launch the planet from $z=0$ with speed $2$. If the launch is at $\psi=+\pi/2$ (stars moving apart), the planet escapes hyperbolically. If it is at $\psi=-\pi/2$ (stars approaching), the planet returns.
\end{prop}
\begin{proof} By \eqref{eq:h}, the change of $h$ over a time interval in which $r$ runs from $p$ to $q$ is $\int_p^q r\,dr\,(z^2+r^2)^{-3/2}$. A \emph{full stroke} is a time interval in which $r$ runs from $\rmi$ to $\rp$ or back. As long as the planet is outbound $z$ increases, so of two consecutive full strokes the earlier one has the larger absolute value.

\emph{Stars moving apart.} Here $h(0)=0$ and the strokes are, in order, a rise $\frac12\to\rp$ (gain $A$), a fall $\rp\to\rmi$ (loss $L_1$), a rise (gain $G_2$), a fall (loss $L_2$), and so on, with $G_k\ge L_k$ for $k\ge2$. We show in Appendix~\ref{app:est} that $A>L_1$. More precisely, $A>0.170\,e$, and $L_1$ and the loss in any initial part of the first fall are below $0.138\,e$. Suppose the planet turned around, at a first time $t^*$. Then $h(t^*)=-1/\rho<0$. Up to $t^*$ it is outbound, so the comparison of strokes holds until then. The loss in an initial part of a later fall is at most the preceding gain, and an initial part of a rise only adds energy. So $h(t^*)\ge0$ if $t^*$ is in the first rise and $h(t^*)\ge A-0.138\,e>0$ otherwise, a contradiction. Hence the planet never returns, and $\frac12c^2=\lim h\ge A-L_1>0$.

\emph{Stars approaching.} Suppose the planet never returns. The strokes are now a fall $\frac12\to\rmi$ (loss $A'$), a rise $\rmi\to\rp$ (gain $G'$), then falls and rises with each fall at least as large as the next rise. So $\lim h\le G'-A'$. We show in Appendix~\ref{app:est} that $A'>G'$, so this is negative. But $\lim h=\frac12c^2\ge0$, a contradiction.\end{proof}

\subsection{Properties of the return map}\label{sec:facts}
A \emph{state} records what has to be known at a passage through $z=0$. For $\mu=0$ it is the pair $x=(\theta,v)$ of the \emph{phase} $\theta$ of the stars, which here is the time $t$ modulo $2\pi$, and the speed $v>0$ of the planet. Let $X$ be the set of states. If the planet returns from $x$, let $T(x)$ be the duration of the excursion and $f(x)$ the next state (after the reflection $z\to-z$). Let $R$ change the sign of the phase and keep everything else. Let $t_0\in(0,\pi)$ be the phase of the stars at launch. For $\mu=0$ it is the time $\frac\pi2-e$ at which $\psi=\frac\pi2$. Put
\[ \vs=\sqrt{2(1+\mu)},\qquad \vc=2\sqrt{1+\mu},\qquad U=[\vs,\vc]. \]
We call $\vs$ the \emph{slow} and $\vc$ the \emph{critical} speed. For $v\in U$ let $x_v\in X$ be the launch state with speed $v$, whose phase is $t_0$.
\begin{enumerate}[label=(F\arabic*)]
\item \emph{Edge.} The set of states that return is open in $X$, and $T$ and $f$ are continuous on it. If $x_k\to x$, all $x_k$ return and $x$ does not, then $T(x_k)\to\infty$.
\item \emph{Reversal.} If $x$ returns and $y=f(x)$, then $Ry\in X$, and $Ry$ returns with $T(Ry)=T(x)$.
\item \emph{Clock.} There are constants $0<\omega_1\le\omega_2$ such that during an excursion the phase advances by an amount $\Theta(x)$ with $\omega_1T(x)\le\Theta(x)\le\omega_2T(x)$, and $\Theta$ is continuous.
\item \emph{Slow launch.} $x_{\vs}$ returns, and $v\mapsto x_v$ is continuous.
\item \emph{Critical speed.} There are $c>0$ and $T_0<\infty$ such that every state with phase $t_0$ and speed at least $\vc$ escapes hyperbolically with limiting speed at least $c$, and every state with phase $-t_0$ and speed at most $\vc$ returns with $T\le T_0$.
\item \emph{Size.} For a planet that returns for ever, the heights of the excursions are bounded if and only if their durations are. More precisely, $|z|\le\bar v\,T$ for a constant $\bar v$.
\end{enumerate}

\begin{lemma}\label{lem:facts} \textup{(F1)--(F6)} hold for $\mu=0$ and every $0<e<1$.\end{lemma}
\begin{proof} (F1) The first statement holds because arrivals are transverse, by Lemma~\ref{lem:basic}(a). If $T(x_k)\to T'<\infty$ along a subsequence, then $T'>0$ by Lemma~\ref{lem:basic}(e), and the orbit of $x$ has $z(T')=0$, so $x$ returns. (F2) Since $r(-t)=r(t)$, an orbit run backwards is again an orbit. (F3) The phase is the time, so $\omega_1=\omega_2=1$. (F4) $\frac12\vs^2=1<1/\rp$, so Lemma~\ref{lem:basic}(d) applies at the start. (F5) For speed exactly $\vc=2$ this is Proposition~\ref{prop:two}. Let $y$ be that orbit at phase $t_0$. By Lemma~\ref{lem:order} a faster planet has $z\ge y$, so it does not return, and its limiting speed $\lim z/t$ is at least that of $y$. At phase $-t_0$ slower planets return sooner. (F6) By Lemma~\ref{lem:basic}(c) returning states have $\frac12v^2\le1/\rmi$, so both directions follow from Lemma~\ref{lem:basic}(e).\end{proof}

\section{The crossing lemma and the coding of orbits}\label{sec:cross}
In this section and in the two sections after it we use only Lemma~\ref{lem:basic}(b) and the facts (F1)--(F6). Everything therefore applies to positive masses as well, once these facts are verified.

\subsection{Long excursions}
\begin{lemma}[long excursions]\label{lem:long} Let $x\in X$ return with $T(x)>T_0$.
\begin{enumerate}[label=(\alph*)]
\item If $f(x)$ has phase $t_0$, its speed is greater than $\vc$, and it escapes hyperbolically with limiting speed at least $c$.
\item If $f(x)$ has phase $-t_0$, its speed is less than $\vc$, and it returns within the time $T_0$.
\end{enumerate}\end{lemma}
\begin{proof} By (F2) the state $Rf(x)$ has the same speed as $f(x)$ and the opposite phase, and it returns after the time $T(x)>T_0$. In (a) it has phase $-t_0$, so by (F5) its speed is greater than $\vc$. In (b) it has phase $t_0$ and returns, so by (F5) its speed is less than $\vc$. In both cases apply (F5) to $f(x)$.\end{proof}

Figure~\ref{fig:mech} shows how the smallest escape speed depends on the phase of the stars for $\mu=0$. By reversal, a planet that arrives at phase $\theta$ is slower than the smallest escape speed at phase $-\theta$, and close to it after a long excursion.

\begin{figure}[t]\centering\includegraphics{fig_speeds.pdf}
\caption{Speeds at the centre, for $e=\frac12$ and $\mu=0$ (numerical). Solid: the smallest escape speed as a function of the stars' phase at launch. Dashed: its mirror image, which is the limit of the arrival speed after very long excursions. In the shaded region a planet that arrives after a long excursion is fast enough to leave again. The markers are the two launches of Figure~\ref{fig:two}.}\label{fig:mech}\end{figure}

\subsection{The crossing lemma}
Let $J=[t_0,2\pi-t_0]$, and lift phases to $\R$, so that $f(x)$ has phase $\theta+\Theta(x)$ if $x$ has phase $\theta$. Fix a rational number $T_*$ greater than $T_0$ and $T(x_{\vs})$. A \emph{crossing path} is a continuous map $\gamma:[0,1]\to X$ with phases in $J$ such that $T(\gamma(0))\le T_*$, $\gamma(s)$ returns for every $s<1$, and $\gamma(1)$ does not return. It leads from ``returns soon'' up to the edge of escape.

\begin{figure}[t]\centering\includegraphics{fig_crossing.pdf}
\caption{The crossing lemma, for $e=\frac12$ and $\mu=0$ (numerical). The curve shows arrival time and arrival speed for launches at phase $t_0$ with speeds increasing towards the edge of escape. In each round the arrival at phase $t_0$ (circle) is above the critical speed and the arrival at phase $-t_0$ (square) is below it. The thick piece, run through from right to left, is the new crossing path. It leads from the square to the first arrival after which the planet does not return.}\label{fig:cross}\end{figure}

\begin{lemma}[crossing lemma]\label{lem:cross} Let $n_0$ be an integer with $2\pi n_0\ge2\pi+\omega_2T_*$. For every crossing path $\gamma$ and every integer $n\ge n_0$ there are $0<s_1<s_2<1$ such that the phase of $f(\gamma(s))$ is $t_0+2\pi n$ at $s_1$, $2\pi-t_0+2\pi n$ at $s_2$, and strictly between these values on $(s_1,s_2)$. Moreover
\begin{enumerate}[label=(\alph*)]
\item $f(\gamma(s_1))$ escapes hyperbolically with limiting speed at least $c$, and $f(\gamma(s_2))$ returns within the time $T_0$;
\item there is a closed interval $I\subset[s_1,s_2]$ such that $f\circ\gamma$ restricted to $I$, with phases reduced by $2\pi n$, is a crossing path (up to an affine change of parameter that reverses orientation).
\end{enumerate}\end{lemma}
\begin{proof} Let $\varphi(s)$ be the phase of $f(\gamma(s))$ for $s<1$. It is continuous and $\varphi(0)\le2\pi-t_0+\omega_2T_*<t_0+2\pi n$. By (F1) and (F3), $\varphi(s)\to\infty$ as $s\to1$. Let $s_2$ be the first parameter with $\varphi(s_2)=2\pi-t_0+2\pi n$ and $s_1$ the last one before $s_2$ with $\varphi(s_1)=t_0+2\pi n$.

(a) For $s\in[s_1,s_2]$ the phase advance is at least $t_0+2\pi n-(2\pi-t_0)>\omega_2T_*$, so $T(\gamma(s))>T_*>T_0$ by (F3). Apply Lemma~\ref{lem:long} at $s_1$ and $s_2$.

(b) By (F1) the set of $s\in[s_1,s_2]$ for which $f(\gamma(s))$ does not return is closed. It contains $s_1$ but not $s_2$. Let $s'$ be its maximum and put $I=[s',s_2]$, run through from $s_2$ to $s'$. At $s_2$ the return time is at most $T_0<T_*$, all states before the end return, and the last one does not.\end{proof}

\subsection{Coding by excursion lengths}
\begin{prop}[coding]\label{prop:code} For every sequence $\mathbf n=(n_1,n_2,\dots)$ of integers $\ge n_0$ there are compact intervals $U\supset I_0\supset I_1\supset\cdots$ of launch speeds such that for $v\in I_k$ the planet returns at least $k$ times, the $j$-th time with phase in $J+2\pi(n_1+\dots+n_j)$ for $j\le k$. Each $I_k$ contains a speed of type \HE\ with limiting speed at least $c$. A speed in $\bigcap I_k$ returns for ever. Its motion is bounded if $\mathbf n$ is bounded and oscillatory if $\mathbf n$ is unbounded. Different sequences have disjoint sets $\bigcap I_k$.\end{prop}
\begin{proof} By (F4) the launch with speed $\vs$ returns, and by (F5) the one with speed $\vc$ does not. Let $v^\circ\in U$ be the smallest speed that does not return, which exists by (F1). Then $v\mapsto x_v$ on $I_0=[\vs,v^\circ]$ is a crossing path. Given $I_k$ such that $v\mapsto f^k(x_v)$ on $I_k$ is a crossing path after reduction of phases, Lemma~\ref{lem:cross} with $n=n_{k+1}$ gives $I_{k+1}$, and the point $s_1$ gives the escaping speed in $I_k$.

Let $v\in\bigcap I_k$. The phase advance of the $j$-th excursion lies between $2\pi n_j-2\pi$ and $2\pi n_j+2\pi$. By (F3) the durations are bounded if and only if $\mathbf n$ is, and by (F6) the same holds for the heights. If two sequences first differ at index $j$, the phases of the $j$-th return lie in two disjoint translates of $J\subset(0,2\pi)$ by multiples of $2\pi$.\end{proof}
In particular, if all $n_j\in\{n_0,n_0+1\}$, then $|z|\le Z$ for ever, where $Z=2\pi(n_0+2)\bar v/\omega_1$.

\begin{cor}\label{cor:unc} In each of the three sets $\{\text{returns for ever}\}$, $\{\text{bounded}\}$, $\{\text{oscillatory}\}$, and in the set $\{|z|\le Z\text{ for ever}\}$, there are uncountably many launch speeds in the interior of $U$ that are limits of speeds of type \HE\ with limiting speed at least $c$.\end{cor}
\begin{proof} There are uncountably many bounded sequences, uncountably many unbounded ones, and uncountably many with values in $\{n_0,n_0+1\}$. For different sequences the sets $\bigcap I_k$ are disjoint compact intervals. Only countably many of them can have positive length. For all others $\bigcap I_k$ is one point, and the escaping speeds in $I_k$ converge to it. It lies in the interior of $U$, because $I_1$ lies in the interior of $I_0$.\end{proof}

Figure~\ref{fig:map} shows the resulting pattern of fates. Such pictures suggest undecidability but do not prove it. Theorem~\ref{thm:A} needs uncountably many non-escaping speeds that are limits of escaping ones, and Theorem~\ref{thm:B} needs such speeds to be found by computation. The crossing lemma provides both.

\begin{figure}[t]\centering\includegraphics[width=\textwidth]{fig2_fractal.png}
\caption{Fates for $e=0.5$ and $\mu=0$ (numerical). (a) Number of returns before escape, by launch phase and speed. Grey launches are still bound after 30 returns or away for more than 60 stellar periods. Each pixel averages the colours of four launches. (b) Four nested windows of launch speeds at $\psi=90^\circ$. In these windows the structure does not simplify under magnification.}\label{fig:map}\end{figure}

\section{Proof of Theorem~\ref{thm:A}: exact machines}\label{sec:exact}
\begin{lemma}\label{lem:halt} If an analytic machine takes one real input, the set of inputs on which it halts is the union of an open set and a countable set.\end{lemma}
\begin{proof} A halting run is described by its finite list of branch outcomes, and there are countably many such lists. Along a fixed list every register is a fixed composition of analytic functions of the input $v$, defined and analytic on an open set $\Omega\subset\R$, which has countably many components. On a component each tested register is either identically zero or has isolated zeros. So the inputs in that component that satisfy all the listed outcomes $>0$, $=0$, $<0$ form an open set together with a countable set. Take the union over components and lists.\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}] The state at time $T$ is a real-analytic function of $(v,T)$. Indeed $dt/d\psi=1-e\cos\psi>0$, so $r(t)$ is analytic, the right-hand side of \eqref{eq:sit} is analytic in $(z,t)$, and $|\ddot z|\le|z|/\rmi^3$ excludes blow-up in finite time. Hence Lemma~\ref{lem:halt} applies. Let $S$ be one of the four sets. It contains no speed of type \HE, and by Corollary~\ref{cor:unc} it contains uncountably many limits of such speeds. If $S=O\cup N$ with $O$ open and $N$ countable, no limit of \HE\ speeds lies in $O$, so uncountably many points lie in $N$, a contradiction. If escape were decidable, some machine would halt exactly on the speeds for which the planet does not escape. This is the first of the four sets, so it is impossible.\end{proof}

The same argument gives a version with a fixed gap. No analytic machine halts on every $v$ for which $|z|\le Z$ for ever and on no $v$ for which the planet escapes with limiting speed at least $c$. The set of \HE\ speeds itself \emph{is} semi-decidable, because a machine can compute the state at times $1,2,3,\dots$ and halt when $z\dot z>0$ and $\frac12|z|\dot z^2>1$. Hyperbolic escape is thus like halting in that a simulation of sufficient precision will show it if it happens.

\section{Proof of Theorem~\ref{thm:B}: ordinary computers}\label{sec:compile}
Since $e$ is computable, so are $t_0$ and, by validated integration, the flow. The constants $n_0,Z,c$ only have to exist, and we may take $c$ rational. ``Returns'' and ``\HE'' can both be confirmed in finite time.

\subsection{Upper bounds}
All statements are for valid inputs. \HE\ is $\Sz_1$ by Lemma~\ref{lem:basic}(b), because $b>0$ at a time with $z\dot z>0$ means that $\frac12|z|\dot z^2>1$ (for $\mu>0$ with $z'$ in place of $\dot z$). ``$|z|\le R$ for ever'' is $\Pz_1$, because its negation is witnessed by one rational time. By Lemma~\ref{lem:basic}(a) it implies that the planet returns for ever, so B is $\Sz_2$. The height $z$ changes sign at every return. So ``returns at least $k$ times'' means that there are rational times $0<q_1<\dots<q_k$ with $(-1)^jz(q_j)>0$ for all $j$, which is $\Sz_1$. Hence ``returns for ever'', that is, at least $k$ times for every $k$, is $\Pz_2$. OS means ``returns for ever and not B'', so it is also $\Pz_2$.

\subsection{Good intervals}
Let $k\ge1$. Call an interval $[\alpha,\beta]\subset U$ with rational ends \emph{good at level $k$} (for $n_1,\dots,n_k$) if
\begin{itemize}
\item every $v\in[\alpha,\beta]$ returns at least $k$ times, the $j$-th time with phase in the interior of $J+2\pi(n_1+\dots+n_j)$;
\item from one end, the \emph{returning end}, the planet returns once more, and this excursion lasts less than $T_*$;
\item from the other end, the \emph{escaping end}, the planet escapes after the $k$-th return, and at some time the quantity $b=\frac12\dot z^2-1/|z|$ of Lemma~\ref{lem:basic}(b) exceeds $c^2/8$, so that the limiting speed is at least $c/2$. (Here the time variable is that of \eqref{eq:sit}, see Section~\ref{sec:mass} for $\mu>0$.)
\end{itemize}
These are open conditions on a compact interval, so goodness can be confirmed by a finite computation.

\begin{lemma}\label{lem:good} A good interval at level $k$ for $(n_1,\dots,n_k)$ contains, for every $n\ge n_0$, a good interval at level $k+1$ for $(n_1,\dots,n_k,n)$. For every $n_1\ge n_0$ there is a good interval at level $1$.\end{lemma}
\begin{proof} Let $v^\circ$ be the speed closest to the returning end for which the planet does not return after the $k$-th return. It exists by (F1). Then $v\mapsto f^k(x_v)$ on the interval between the returning end and $v^\circ$ is a crossing path after reduction of phases. Take $s_1,s_2$ from Lemma~\ref{lem:cross}, regarded as launch speeds. Between them all speeds return $k+1$ times, the last time with phase in the interior of the required interval. By part (a) of that lemma $s_2$ has the property of a returning end at level $k+1$, since $T_0<T_*$, and $s_1$ that of an escaping end, since $b$ tends to at least $c^2/2$. Both properties are open, so rational points between $s_1$ and $s_2$ and close to them are the ends of a good interval. For level $1$ apply the same argument to the crossing path $I_0$ of Proposition~\ref{prop:code}.\end{proof}

\subsection{The compiler}
We encode a symbol $a\in\N$ either by $n_{k+1}=n_0+2a$ or by $n_{k+1}=n_0+2a+1$. Since the two choices give disjoint subintervals of the current interval, one of them has at most half its length. Hence a search always finds, inside a good interval, a good interval at the next level that encodes the prescribed symbol and is at most half as long. Any computable way of choosing the symbols step by step therefore yields a computable speed $v$, and $v$ is obtained uniformly from the choice. We call this procedure the \emph{compiler}.

\subsection{Hardness}
\emph{Halting problem.} Start with a good interval at level $1$ with symbol $0$. Simulate $M$. After each step that does not halt, pass to the next level, again with symbol $0$. If $M$ halts, at once or later, stop and output the escaping end of the current interval. Then the planet escapes with limiting speed at least $c/2$. If $M$ runs for ever, all $n_j\in\{n_0,n_0+1\}$, so $|z|\le Z$ for ever. This proves the last statement of the theorem (with $c/2$ in place of $c$). The program that computes $v_M$ is obtained from $M$ without knowing whether $M$ halts. A method that decides hyperbolic escape could be given this program, and its answer would tell whether $M$ halts. By Turing's theorem there is no such method. Together with the upper bound this proves the $\Sz_1$-completeness.

\emph{Bounded and oscillatory motion.} Deciding whether a computably enumerable set $W$ is finite is $\Sz_2$-complete \cite[Ch.~IV]{soare}. When passing to level $k$ choose the symbol $k$ if a new element of $W$ appears at stage $k$ of its enumeration, and $0$ otherwise. This gives a speed $v_W$, and the program that computes it is obtained from the one that enumerates $W$. If $W$ is finite, only finitely many symbols differ from $0$, so the numbers $n_j$ are bounded, and by Proposition~\ref{prop:code} the motion is bounded. If $W$ is infinite, arbitrarily large symbols occur and the motion is oscillatory. So whoever can tell whether the motion is bounded, or whether it is oscillatory, can tell whether $W$ is finite. Together with the upper bounds this proves that boundedness is $\Sz_2$-complete and oscillation is $\Pz_2$-complete.\qed

\begin{figure}[t]\centering\includegraphics[width=\textwidth]{fig3_computation.png}
\caption{A compiled launch speed (numerical, $e=0.5$, $\mu=0$). The number of stellar periods spent on each excursion spells out the state and the symbol read at each of the 21 steps of the ``busy beaver'' with three states and two symbols. This is the Turing machine of its size that runs longest before it halts \cite{lin}. When the machine halts, the planet leaves. The initial data contain one number, $v=1.739310931404156612267158542745992501417$. Integrated from these 40 digits alone, the planet reproduces all 21 steps, but with 30 digits it goes wrong after step 16.}\label{fig:tm}\end{figure}

\subsection{Consequences}
\begin{rem}[independence from ZFC] For the machine that searches for a contradiction in ZFC set theory, the compiler gives an explicit launch speed that can be computed digit by digit, and the planet with this speed escapes if and only if ZFC is inconsistent. If ZFC is consistent then the planet never leaves, but ZFC cannot prove this. Since ZFC does prove that the compiler is correct, a proof of ``the planet never leaves'' would give it a proof of its own consistency, contradicting G\"odel's second theorem. An analogous statement holds for every problem as hard as the halting problem.\end{rem}

\begin{rem}[waiting time and limiting speed] No computable function bounds the number of returns before a hyperbolic escape in terms of the program that computes the launch speed, or of its length. If $M$ halts after $k$ steps, the planet with speed $v_M$ returns at least $k$ times before it escapes, so such a bound would decide whether $M$ halts. The number of returns can grow like the busy beaver function (Figure~\ref{fig:tm}).

The limiting speed is not computable either. For the speeds $v_M$ the limit of $|z(t)|/t$ as $t\to\infty$ is $0$ if $M$ does not halt and at least $c$ if it does. It follows that no program computes this limit from a program for the launch speed, not even up to an error of $c/3$.\end{rem}

\subsection{Other inputs}
The compiler needs only a family of launches that leads from ``returns soon'' to the edge of escape.

\begin{prop}[other inputs]\label{prop:inputs} Let $\mu=0$. The statements of Theorems~\ref{thm:A} and~\ref{thm:B} also hold in the following settings, where fixed data have to be computable for Theorem~\ref{thm:B}.
\begin{enumerate}[label=(\alph*)]
\item The planet is launched from a fixed height at a fixed time, away from the centre. The input is its speed.
\item The planet is launched as before with a certain fixed rational speed. The input is the eccentricity $e\in(0,1)$.
\item The planet is launched at phase $-t_0$ with speed $v\ge2$, which is the input. Every such planet has come from infinity. Permanent capture \cite{capture} is therefore undecidable.
\end{enumerate}\end{prop}
\begin{proof}[Proof in outline] (a) Slow launches come back to the centre and fast ones do not. Towards the smallest speed $v^\circ$ above a returning one that does not return, the time $T_1$ of the first arrival tends to $\infty$. Run backwards from this arrival, the orbit is a launch from the centre whose excursion lasts at least $T_1$. So Lemma~\ref{lem:long} holds for the first arrival if $T_1>T_0$, and the proof of Lemma~\ref{lem:cross} gives a crossing path among the first arrivals in every late round. From there on nothing changes.

(b) By Proposition~\ref{prop:two} the launch with speed $2$ escapes hyperbolically for $e=\frac12$. This is an open condition, so it also holds for some rational speed $v_*<2$. For $e=0$ the energy $h$ is conserved and negative for the speed $v_*$, so the planet returns, and by continuity it does so for all small $e$. Now let states be triples $(e,\theta,v)$, where $e$ stays constant along the orbit. The constants in (F1)--(F6) can be chosen uniformly for $e$ in a compact subinterval of $(0,1)$, and the launches with speed $v_*$ contain a crossing path from a small $e$ to the smallest larger one for which the planet does not return. The proof of Lemma~\ref{lem:cross} applies with $t_0=t_0(e)$, and the rest of the argument is unchanged.

(c) Run backwards, the orbit is a launch at phase $t_0$ with speed $v\ge2$, which escapes by (F5). Forwards, the launch with $v=2$ returns within the time $T_0$ by (F5), and fast launches do not return. The phase $2\pi-t_0$ of these launches lies in $J$. So the launches from $v=2$ to the smallest speed that does not return form a crossing path. Sections~\ref{sec:cross} to~\ref{sec:compile} apply to it, so it is undecidable whether such a planet returns for ever, that is, whether it is captured permanently.\end{proof}

\section{Proof of Theorem~\ref{thm:C}(a): small positive masses}\label{sec:mass}
Let $\mu>0$. It remains to verify (F1)--(F6).

\subsection{Equations and conserved quantities}
Let $\pm q\in\R^2$ be the positions of the stars relative to their midpoint, in the plane perpendicular to the axis, $r=|q|$, and $z$ the height of the planet above the midpoint. By the centre we mean this midpoint, which moves if $\mu>0$. Each star is accelerated by the other star by $-q/(8r^3)$ and by the planet by $\mu(-q,z)/\rho^3$. Hence the midpoint has acceleration $\mu z/\rho^3$, the planet has acceleration $-z/\rho^3$, and
\begin{equation}\label{eq:motion} \ddot z=-\frac{(1+\mu)z}{\rho^3},\qquad \ddot q=-\frac q{8r^3}-\frac{\mu q}{\rho^3}. \end{equation}
In the time $\tau=\sqrt{1+\mu}\,t$ the first equation is \eqref{eq:sit}. We write dots for $d/dt$ and primes for $d/d\tau$, so $z''=-z/\rho^3$, and we measure the duration $T$ of excursions and limiting speeds in the time $\tau$. In the time $t$ limiting speeds are larger by the factor $\sqrt{1+\mu}$, so lower bounds for them remain valid.

The force on $q$ is central, so the number $C=q\times\dot q=q_1\dot q_2-q_2\dot q_1$ is conserved. Let $E=\frac12|\dot q|^2-\frac1{8r}$ be the energy of the stars. Then $\dot E=-\mu\,q\cdot\dot q/\rho^3$ and $\frac d{dt}\frac12z'^2=-z\dot z/\rho^3$, and $q\cdot\dot q+z\dot z=\rho\dot\rho$. So
\begin{equation}\label{eq:H} H=E+\mu G,\qquad G=\tfrac12z'^2-\frac1\rho, \end{equation}
is conserved. For a passage through $z=0$ with speed $v$ put $\nu=\frac12z'^2=\frac{v^2}{2(1+\mu)}$. So $\nu=1$ at the slow speed $\vs$ and $\nu=2$ at the critical speed $\vc$. The stars of Section~\ref{sec:fates} have $E=-\frac18$ and $C=C_e:=\frac14\sqrt{1-e^2}$, and all motions below have $C=C_e$. Put
\begin{equation}\label{eq:Rpm} R_\pm=\tfrac12\Bigl(1+8\mu\pm\sqrt{(1+8\mu)^2-(1-e^2)}\Bigr). \end{equation}

\begin{lemma}[a priori bounds]\label{lem:apriori} If $C=C_e$ and $H\le-\frac18$, then the solution exists for all time and $\Rm\le r\le\Rp$.\end{lemma}
\begin{proof} As $\rho\ge r$, we have $\frac12|\dot q|^2\le-\frac18+(\frac18+\mu)\frac1r$. The left side is at least $C_e^2/(2r^2)=(1-e^2)/(32r^2)$. Multiplying by $8r^2$ gives $r^2-(1+8\mu)r+\frac14(1-e^2)\le0$, which is the claim. So $r$ and $|\dot q|$ are bounded, $r$ is bounded away from $0$, and $|z''|\le|z|/\Rm^3$. This excludes blow-up in finite time.\end{proof}
Hence Lemma~\ref{lem:basic} applies with these $R_\pm$. Lemma~\ref{lem:order} applies too. For a fixed orbit, $r(\tau)$ is a continuous function of $\tau$. That it differs from orbit to orbit does no harm, because we only compare $z$ with solutions for a bound of $r$ that holds for all orbits considered.

\subsection{States and absence of drift}
For $\mu=0$ the phase of the stars is the time modulo $2\pi$. For $\mu>0$ the planet disturbs the stars, so their motion need not be periodic and we need another clock. Put $\kappa=\frac12(1-e^2)=8C_e^2$. Since $C=C_e$, the distance $r$ satisfies
\begin{equation}\label{eq:radial} \ddot r=\frac{C_e^2}{r^3}-\frac1{8r^2}-\frac{\mu r}{\rho^3}=-\frac{r-\kappa}{8r^3}-\frac{\mu r}{\rho^3}. \end{equation}
Without the planet, $r=\kappa$ is the circular orbit, and on every other bound orbit the point $(r,\dot r)$ runs round and round the point $(\kappa,0)$. We use the angle of this motion as the clock. Let the \emph{phase} $\theta$ of the stars be defined by
\begin{equation}\label{eq:clock} \kappa-r=s\cos\theta,\qquad \dot r=s\sin\theta,\qquad s>0. \end{equation}
It is $0$ when the stars are closest and $\pi$ when they are farthest apart. The launch position is the same as before, $r=\frac12$ and $\dot r=\frac e2$. Only the clock is different, so the phase at launch is now
\[ t_0=\tfrac\pi2+\arctan e\in(0,\pi), \]
and the states with phase $\pm t_0$ are those with $r-\kappa=e|\dot r|$ and $\pm\dot r>0$.

At a passage through $z=0$ the motion is determined, up to a rotation about the axis and the reflection $z\to-z$, by $(r,\dot r,\nu)$, since $C=C_e$. Here
\[ E=\frac{\dot r^2}2+\frac{C_e^2}{2r^2}-\frac1{8r},\qquad \frac{\partial E}{\partial r}=\frac{r-\kappa}{8r^3},\qquad \frac{\partial E}{\partial\dot r}=\dot r. \]
Thus $E$ increases along every ray from $(\kappa,0)$, and its minimum, at this point, is $-\frac1{8(1-e^2)}$. Put
\begin{equation}\label{eq:En} \En=\Bigl[-\tfrac18-\mu\bigl(1+\tfrac1{\Rm}-\tfrac1{\Rp}\bigr),\ -\tfrac18+\tfrac\mu{\Rm}\Bigr]. \end{equation}
We assume from now on that
\begin{equation}\label{eq:A1}\tag{A1} \Rp<1\quad\text{and}\quad\En\subset\bigl(-\tfrac1{8(1-e^2)},\,0\bigr). \end{equation}
For fixed $e$ this holds for all small $\mu$. Then $A=\{(r,\dot r):E\in\En\}$ is a compact annulus around $(\kappa,0)$, so $\theta$ is defined and smooth on $A$.

Let $X$ be the set of $(r,\dot r,\nu)$ with $0<\nu\le1/\Rm$ and $-\mu\le H+\frac18\le0$. At $z=0$ we have $G=\nu-\frac1r$. As $\Rm\le r\le\Rp$, $G$ lies between $-1/\Rm$ and $1/\Rm-1/\Rp$, so $E=H-\mu G\in\En$ and $(r,\dot r)\in A$. For the launch states $r=\frac12$, $E=-\frac18$, $1\le\nu\le2$ and $H+\frac18=\mu(\nu-2)$, and $\Rm<\frac12$ by \eqref{eq:Rpm}, so they lie in $X$.

\begin{lemma}[no drift]\label{lem:nodrift} During every excursion that starts in $X$ we have $E\in\En$. If the planet returns, the next state lies in $X$ again.\end{lemma}
\begin{proof} While $z'\ge0$ we have $G\ge-1/\rho\ge-1/\Rm$ and, as $r\le\Rp$,
\[ G\le\nu-\int_0^z\frac{u\,du}{(u^2+\Rp^2)^{3/2}}-\frac1{\sqrt{z^2+\Rp^2}}=\nu-\frac1{\Rp}\le\frac1{\Rm}-\frac1{\Rp}. \]
So $E=H-\mu G\in\En$. If the planet returns, the time-reversed excursion returns too. So its initial $\nu'$ satisfies $\nu'\le1/\Rm$ by Lemma~\ref{lem:basic}(c), and the same estimate holds on the way back. As $H$ is conserved, the next state lies in $X$.\end{proof}
The interval $\En$ is the same for every excursion, however many there are, so the disturbances of the stars cannot accumulate.

\begin{lemma}[clock]\label{lem:clock} Along every excursion that starts in $X$, with $x=\kappa-r$ and $s^2=x^2+\dot r^2$,
\begin{equation}\label{eq:rate} \dot\theta=\frac1{s^2}\Bigl(\frac{x^2}{8r^3}+\dot r^2\Bigr)-\frac{\mu r}{\rho^3}\,\frac x{s^2}. \end{equation}
The first term lies between the smaller and the larger of the numbers $1$ and $1/(8r^3)$. The second is at most $\mu/(\Rm^2s)$ in absolute value.\end{lemma}
\begin{proof} We have $\dot\theta=(x\ddot r-\dot x\dot r)/s^2$ and $\dot x=-\dot r$. Insert \eqref{eq:radial}. The first term is a weighted mean of $1/(8r^3)$ and $1$. For the second use $|x|\le s$ and $r/\rho^3\le r^{-2}\le\Rm^{-2}$.\end{proof}
Without the planet the clock therefore always runs forwards, and a light planet does not change this.

\begin{defn}\label{def:adm} A pair $(e,\mu)$ with $0<e<1$ and $\mu>0$ is \emph{admissible} if \eqref{eq:A1} holds and
\begin{enumerate}[label=\textup{(A\arabic*)},start=2]
\item there are $0<\omega_1\le\omega_2$ such that $\omega_1\le\theta'\le\omega_2$ along all excursions that start in $X$;
\item there is $c>0$ such that every state in $X$ with phase $t_0$ and $\nu\ge2$ escapes hyperbolically with limiting speed at least $c$;
\item there is $T_0<\infty$ such that every state in $X$ with phase $-t_0$ and $\nu\le2$ returns with $T\le T_0$.
\end{enumerate}\end{defn}

\begin{prop}\label{prop:adm} If $(e,\mu)$ is admissible, then \textup{(F1)--(F6)} hold, and with them Theorems~\ref{thm:A} and~\ref{thm:B} for launch speeds in $U$.\end{prop}
\begin{proof} (F1) has the same proof as in Lemma~\ref{lem:facts}. (F2) Running an orbit backwards changes the sign of $\dot r$, and so of $\theta$, and the sign of $C$. A reflection of the plane of the stars restores $C$. The conditions that define $X$ do not change. (F3) is (A2). (F4) At the slow speed $\nu=1<1/\Rp$, so Lemma~\ref{lem:basic}(d) applies. (F5) is (A3) and (A4). (F6) follows from Lemma~\ref{lem:basic}(e), since $z'\le\sqrt{2/\Rm}$.

Hence Sections~\ref{sec:cross} to~\ref{sec:compile} apply. By Lemma~\ref{lem:apriori} solutions with $v\in U$ exist for all time and have $r\ge\Rm$, so the state at time $T$ is a real-analytic function of $(v,T)$, and Lemma~\ref{lem:halt} applies to launch speeds in the interior of $U$. If $e$ and $\mu$ are computable, so is the flow, as the proof of Theorem~\ref{thm:B} requires.\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}(a)] We show that $(e,\mu)$ is admissible if $\mu$ is small. Let $\mu\to0$ with $e$ fixed. Then $R_\pm\to r_\pm$, and $\En$ shrinks to $\{-\frac18\}$. So $A$ shrinks to the curve $E=-\frac18$, on which $s$ has a positive minimum, and (A2) follows from Lemma~\ref{lem:clock}.

Since $E$ increases along rays from $(\kappa,0)$, the launch state is the only point with phase $t_0$ and $E=-\frac18$. So for small $\mu$ all states in $X$ with phase $t_0$ have $(r,\dot r)$ close to $(\frac12,\frac e2)$, and those with phase $-t_0$ have $(r,\dot r)$ close to $(\frac12,-\frac e2)$. Let $r_0(t)$ be the distance \eqref{eq:kepler} for $\mu=0$, and let $t_1=\frac\pi2-e$, so $r_0(\pm t_1)=\frac12$ and $\dot r_0(\pm t_1)=\pm\frac e2$. The last term in \eqref{eq:radial} is at most $\mu\Rm^{-2}$, wherever the planet is. Also $\tau/t\to1$. By continuous dependence on the initial values and on this term, for every $S$ and $\eps>0$ and all small $\mu$, every excursion that starts in $X$ with phase $\pm t_0$ satisfies
\begin{equation}\label{eq:rclose} |r(\tau)-r_0(\pm t_1+\tau)|\le\eps\qquad\text{for }0\le\tau\le S, \end{equation}
as long as it lasts.

(A3) Let $y$ be the solution of \eqref{eq:sit} with $y(0)=0$, $y'(0)=2$ and $r_0(t_1+\tau)$ in place of $r$. By Proposition~\ref{prop:two} it escapes hyperbolically. So by Lemma~\ref{lem:basic}(b) there is a time $S$ with $y>0$ on $(0,S]$, $y'(S)>0$ and $\frac12y'^2-1/y>0$ at $S$. For small $\eps$ the same is true of the solution $y_2$ for $r_2(\tau)=r_0(t_1+\tau)-\eps$, $\tau\le S$. Put $r_2=\frac14(1-e)$ for $\tau>S$, which is less than $\Rm$ for small $\mu$. By Lemma~\ref{lem:basic}(b), $y_2'$ tends to some $c>0$. For a state with phase $t_0$ and $\nu\ge2$ we have $r\ge r_2$ during its excursion by \eqref{eq:rclose}, so $z\ge y_2$ by Lemma~\ref{lem:order}. Hence $z$ does not return, and $\lim z'=\lim z/\tau\ge c$.

(A4) Now let $y$ be the solution with $y(0)=0$, $y'(0)=2$ and $r_0(-t_1+\tau)$ in place of $r$. By Proposition~\ref{prop:two} it returns at some time $T'$. Let $S=T'+1$. For small $\eps$ the solution $y_1$ for $r_1=r_0(-t_1+\tau)+\eps$ returns before $S$. For a state with phase $-t_0$ and $\nu\le2$, Lemma~\ref{lem:order} gives $z\le y_1$ as long as $z>0$. So $T\le S$.

Thus \eqref{eq:A1} and (A2)--(A4) hold for all small $\mu$, and Proposition~\ref{prop:adm} gives the theorem.\end{proof}

\section{Proof of Theorem~\ref{thm:C}(b): explicit masses}\label{sec:explicit}
The program \texttt{verify\_mu.py} verifies \eqref{eq:A1} and (A2)--(A4) for all $0<\mu\le\mu_1$ at once and for all $e$ in a given interval. It uses the ball arithmetic of Arb \cite{johansson} through \texttt{python-flint}, which encloses all rounding errors.

\paragraph{(A1).} $\Rm$ decreases and $\Rp$ increases with $\mu$, and $\En$ grows. It is therefore enough to check $\mu=\mu_1$, and the values of $R_\pm$ and $\En$ at $\mu_1$ are valid bounds for all smaller $\mu$.

\paragraph{The clock as a function of the angle.} Since $E$ increases along every ray from $(\kappa,0)$, the angle $\theta$ and the energy $E\in\En$ determine $s$, and so $r$ and $\dot r$. To enclose $s$ it is enough to check the sign of $E(s,\theta)-E$ on both sides of an approximate solution. For fixed $E$ the distance $r$ is an even function of $\theta$ that increases on $[0,\pi]$, and for fixed $\theta$ it is monotone in $E$. Bounds for $r$ on an interval of angles therefore need only finitely many such solutions. With $0\le r/\rho^3\le r^{-2}$, formula \eqref{eq:rate} then gives bounds of $\theta'=\dot\theta/\sqrt{1+\mu}$ for any interval of angles, valid for all $E\in\En$, all $0<\mu\le\mu_1$ and all positions of the planet.

\paragraph{(A2).} The program computes these bounds on small intervals that cover $[0,\pi]$ and checks that the lower ones are positive.

\paragraph{(A3).} At phase $t_0$ the angle is known exactly. The program advances a lower and an upper bound of $\theta$ in steps of length $h=\frac1{50}$ in $\tau$. For each step it guesses an interval of angles, bounds $\theta'$ on this interval, and checks with these bounds that the angle cannot leave the interval during the step. Then it moves the lower bound at the lowest and the upper bound at the highest of these speeds. In this way $\theta$ lies in a known interval at every time, and the program obtains for each step a constant lower bound $r_2$ of $r$. Then it solves \eqref{eq:sit} for $r_2$, with $y_2(0)=0$ and $y_2'(0)=2$, by a Taylor method of order $10$ with an enclosure of the remainder, until $\frac12y_2'^2>(y_2^2+\Rm^2)^{-1/2}$. Put $r_2=\Rm$ from then on. As in Lemma~\ref{lem:basic}(c), $y_2'$ stays above a positive constant $c$. Lemma~\ref{lem:order} gives $z\ge y_2$ for all $\nu\ge2$, which proves (A3).

\paragraph{(A4).} In the same way the program uses upper bounds $r_1$ of $r$, starting from the angle $-t_0$, and solves for $y_1$ with $y_1'(0)=2$ until $\frac12y_1'^2<(y_1^2+\Rp^2)^{-1/2}$. Put $r_1=\Rp$ from then on. By Lemma~\ref{lem:basic}(d), $y_1$ returns at a finite time $T_0$, and $z\le y_1$ for all $\nu\le2$, which proves (A4).

\paragraph{Result.} For $e=\frac12$ and $\mu_1=\frac1{500}$ the program finds $\Rm\approx0.242$, $\Rp\approx0.774$ and $\En\approx[-0.133,-0.117]$. The escape test succeeds at $\tau=0.58$, where $y_2\approx0.98$, and the return test at $\tau=0.50$, where $y_1\approx0.84$. The three intervals of eccentricities are covered by $25$, $50$ and $93$ subintervals. Only very short integrations are needed, and the whole computation takes about a minute. So all pairs $(e,\mu)$ in the theorem are admissible, and Proposition~\ref{prop:adm} applies to them.\qed

\paragraph{Larger planets.} The bounds on the mass come from the method of proof, which uses the worst values of energy and phase independently of each other. For $e=\frac12$ the program still succeeds with $\mu_1=\frac1{300}$. The numerical thresholds in Table~\ref{tab:num} suggest that the asymmetry in (A3) and (A4) persists for much larger planets. For large $\mu$ the planet changes the orbit of the stars substantially, and (A2) would have to be replaced by another way of counting their revolutions. As $e\to0$ the asymmetry disappears, so the masses allowed by this method tend to $0$.

\begin{table}[ht]
\centering
\begin{tabular}{ccccccc}
\toprule
 & \multicolumn{2}{c}{$e=0.2$} & \multicolumn{2}{c}{$e=0.5$} & \multicolumn{2}{c}{$e=0.8$}\\
$\mu$ & apart & together & apart & together & apart & together\\
\midrule
0   & 1.950 & 2.051 & 1.876 & 2.127 & 1.805 & 2.198\\
0.1 & 2.076 & 2.170 & 2.008 & 2.240 & 1.941 & 2.305\\
0.3 & 2.301 & 2.382 & 2.239 & 2.440 & 2.178 & 2.488\\
1   & 2.911 & 2.933 & 2.878 & 2.954 & 2.831 & 2.976\\
\bottomrule
\end{tabular}
\caption{Numerical escape thresholds for launches at mean separation, with the stars moving apart
($\psi=\pi/2$) or together ($\psi=-\pi/2$). Found by bisection, where a launch that is undecided after the time $t=
1500$ counts as returning (script \texttt{thresholds.py}).}
\label{tab:num}
\end{table}

\section{Undecidability without simulation}\label{sec:sim}
\subsection{The run is stored in the launch speed}
In Figure~\ref{fig:tm} the run of the machine is already stored in the digits of the launch speed, and the planet only plays it back. Miranda and Ramos exclude such encodings from their definition of simulation \cite[Remark 2]{miranda}. They require that the point that represents a computational state has an exact finite description, so that the computation is carried out by the dynamics and is not hidden in the encoding. The launch speeds $v_M$ are computable but not constructed in this stronger sense, so we do not claim that the three-body problem is Turing complete.

Our theorems answer a different question, namely whether a method exists that decides escape. The initial state contains much information, but the stars, the planet and the force are the same for all programs, and $v_M$ is computed from $M$ without knowing whether $M$ halts. In Theorem~\ref{thm:A} the machine even receives the launch speed exactly, with everything that is stored in its digits, and still cannot decide escape. So a system need not itself be a computer for undecidability to occur. Here it arises because the long-term behaviour can depend on all digits of the initial state.

\subsection{No robust computation}
For a planet of mass zero, a simulation that tolerates errors is impossible. It would need a whole set of launch states, of positive area, for each configuration of the machine. Because the return map preserves area and the total area available is finite, the machine must halt or repeat a configuration. Smith argued in general terms that self-correcting motion is impossible under laws that preserve phase-space volume, such as Newton's \cite{smith}. The following proposition is a precise statement of this kind. Let $\mu=0$, let $D$ be the set of states $(t,v)$ that return, with $t$ modulo $2\pi$, and $f$ the return map.

\begin{prop}[no robust computation]\label{prop:robust} Represent the configurations $\sigma$ of a deterministic machine by disjoint measurable sets $O_\sigma$ of states $(t,v)$, $v>0$, with $O_\sigma\subset D$ if $\sigma$ is not halting. Suppose that for every non-halting $\sigma$, with successor $\sigma'$, some iterate $f^{m(\sigma)}$, $m(\sigma)\ge1$, is defined on all of $O_\sigma$ and maps it into $O_{\sigma'}$. If $O_\sigma$ has area $a>0$ with respect to $v\,dv\,dt$, then the run from $\sigma$ visits at most $4\pi/((1-e)a)$ different non-halting configurations. In particular it halts or repeats a configuration.\end{prop}
\begin{proof} Equation \eqref{eq:sit} is Hamiltonian with energy $h=\frac12\dot z^2-1/\rho$, so $f$ preserves the restriction of $d\dot z\wedge dz-dh\wedge dt$ to $z=0$, which is $-v\,dv\wedge dt$. Hence $f$ preserves the area $v\,dv\,dt$, and it is injective by (F2). Therefore every non-halting configuration $\sigma''$ on the run has a set $O_{\sigma''}\subset D$ that contains an image of $O_\sigma$ and has area at least $a$. These sets are disjoint. By Lemma~\ref{lem:basic}(c) states in $D$ have $\frac12v^2\le1/\rmi$, so the area of $D$ is at most $2\pi/\rmi=4\pi/(1-e)$. Hence there are at most $4\pi/((1-e)a)$ of these sets, which is the bound claimed. A run that neither halts nor repeats a configuration would visit infinitely many.\end{proof}

Runs of any fixed finite length can be followed robustly, because the conditions that define a good interval are open. The proposition shows that the tolerance must shrink to zero as the runs get longer. This does not contradict Theorem~\ref{thm:B}, because each speed $v_M$ gives a single launch state, which has area zero.

\section{Discussion}\label{sec:status}
\subsection{Scope}
Although the theorems exclude a method that is right for \emph{every} launch speed, they do not say that typical cases are hard. In a numerical experiment with $e=0.5$, $\mu=0$ and 20\,001 speeds, $87\%$ of the launches that escaped within 200 returns did so before the tenth return (script \texttt{bound\_fraction.py}). Theorem~\ref{thm:C} concerns special initial data, in which the stars have equal masses and the configuration is exactly symmetric. Without the symmetry the return map acts on a space of higher dimension, and the intermediate value argument of Lemma~\ref{lem:cross} does not apply.

\subsection{Rational launch speeds}
If the launch speed must be a fraction, no topological argument like the one for Theorem~\ref{thm:A} can work, because there are only countably many fractions. An analytic machine even decides escape for all rational $v$, because one real constant can hold all the answers in its binary digits. For ordinary computers the question is open. Hyperbolic escape is recognised in finite time, and an orbit enclosed by an invariant curve can in principle be certified as bounded by a finite computation \cite{fhl}. Hence escape may be decidable for fractions, although some speeds, such as those of oscillatory motions, are in neither class, and we do not know whether any of them is a fraction. For three positive masses in general position the invariant tori have too low a dimension to enclose other orbits. This is where we would look for undecidability with rational data.

\section{Computer checks and code}\label{sec:check}
\subsection{Logical dependence}
Theorems~\ref{thm:A}, \ref{thm:B} and~\ref{thm:C}(a) are proved here from scratch. The numerical inequalities in Appendix~\ref{app:est} involve only fractions and have been recomputed exactly (\texttt{prop22\_exact.py}). Theorem~\ref{thm:C}(b) and the example in Corollary~\ref{cor:full} depend on \texttt{verify\_mu.py}, but the last sentence of that corollary follows from Theorem~\ref{thm:C}(a) alone. The figures and Table~\ref{tab:num} are illustrations. Proposition~\ref{prop:inputs} is proved only in outline, and no other result depends on it.

\subsection{Formal verification}
Theorem~\ref{thm:A} is proved in Lean~4 with Mathlib, without unproved assumptions. So is the part of Theorem~\ref{thm:C}(a) about exact machines, for three bodies in $\R^3$ that satisfy Newton's equations. In both cases the machines do not have the exact state at time $T$ as a primitive. Including it would only require formalising the classical fact that the state is a real-analytic function of $(v,T)$. 

The hardness statements of Theorem~\ref{thm:B} are proved in Lean for $\mu=0$ and for three bodies with any sufficiently small $\mu>0$, under one assumption: some program computes the motion to any accuracy from a dyadic launch speed and a dyadic time. This is a standard fact of computable analysis when $e$ and $\mu$ are computable \cite{gzb}. We have not formalised the upper bounds in Theorem~\ref{thm:B}, the explicit masses of Theorem~\ref{thm:C}(b), or Propositions~\ref{prop:inputs} and~\ref{prop:robust}.

\subsection{Code}
The Lean files and the scripts named in this paper are available at \href{https://github.com/timkmecl/three-body-undecidability}{github.com/timkmecl/three-body-undecidability}. Its README gives the names of the theorems in Lean and lists the definitions that a reader has to compare with the text.

\appendix
\section{The estimates in Proposition~\ref{prop:two}}\label{app:est}
We use the notation of the proof of Proposition~\ref{prop:two}. We have to show $A>0.170\,e$, that $L_1$ and the loss in any initial part of the first fall are below $0.138\,e$, and that $A'>G'$.

Write $x$ for the change of $\psi$ since launch and $s=x\pm e(1-\cos x)$ for the time since launch. As $\dot z\le2$ we have $z\le2s$, so
\begin{equation}\label{eq:A} A,A'\;\ge\;\frac e4\int_0^{\pi/2}\frac{(1\pm e\sin x)\cos x\;dx}{\bigl(4s^2+\frac14(1\pm e\sin x)^2\bigr)^{3/2}}. \end{equation}
For the other direction we need lower bounds on the height. We have $\frac12\dot z^2\ge(z^2+\rp^2)^{-1/2}$, during the first stroke for $+$ because $h\ge0$, and at all times for $-$ by Lemma~\ref{lem:basic}(d), since there the planet is assumed not to return. Integrating $\dot z(z^2+\rp^2)^{1/4}\ge\sqrt2$ and using that $z$ increases, we get
\begin{equation}\label{eq:zlow} z\,(z^2+\rp^2)^{1/4}\ge\sqrt2\,s \qquad\text{at time $s$ after launch.}\end{equation}
Finally, while $r$ runs between $p<q$ and $z\ge\zeta$, the change of $h$ is at most
\begin{equation}\label{eq:gap} \frac1{\sqrt a}-\frac1{\sqrt b}=\frac{q^2-p^2}{\sqrt a\sqrt b\,(\sqrt a+\sqrt b)},\qquad a=\zeta^2+p^2,\quad b=\zeta^2+q^2. \end{equation}

\emph{$A>L_1$.} The fall starts at time $\frac\pi2+e>\frac\pi2$. Since $1.5\,(1.5^2+1)^{1/4}<2.03<\sqrt2\cdot\frac\pi2$, \eqref{eq:zlow} gives $z>1.5$ from then on, and here $p=\rmi>0$ and $q=\rp>\frac12$. So $a>2.25$, $b>2.5$ and the loss is below $0.138\,e$ by \eqref{eq:gap}. In \eqref{eq:A} keep only $0\le x\le\frac14$. On $[0,\frac18]$ we have $s\le\frac{17}{128}$, $r\le\frac9{16}$, so the denominator is below $0.4^{3/2}<0.256$, and $\cos x>0.99$. On $[\frac18,\frac14]$ we have $s\le\frac9{32}$, $r\le\frac58$, so the denominator is below $0.71^{3/2}<0.604$, and $\cos x>0.96$. Hence $A>\frac e{32}\bigl(\frac{0.99}{0.256}+\frac{0.96}{0.604}\bigr)>0.170\,e$.

\emph{$A'>G'$.} Split the rise at $r=\frac12$. Its first part starts at time $\frac\pi2-e$ and its second part at time $\pi-2e$. If $z\ge z_1$ and $z\ge z_2$ at these times, \eqref{eq:gap} with $(p,q)=(\rmi,\frac12)$, $\zeta=z_1$ and with $(p,q)=(\frac12,\rp)$, $\zeta=z_2$ bounds $G'$. Here $q^2-p^2$ is $\frac e4(2-e)$ and $\frac e4(2+e)$. For $A'$ keep $0\le x\le\frac12$ in \eqref{eq:A}, divide it into eight equal steps, and on each step $[x_1,x_2]$, for $e\in[e_1,e_2]$, use
\[ (1-e\sin x)\cos x\ge(1-e_2x_2)\Bigl(1-\frac{x_2^2}2\Bigr),\quad s\le x_2-e_1\Bigl(\frac{x_2^2}2-\frac{x_2^4}{24}\Bigr),\quad 1-e\sin x\le1-e_1\Bigl(x_1-\frac{x_1^3}6\Bigr). \]
The second inequality holds because $s=x-e(1-\cos x)$ increases with $x$. The table shows the result with the worst value of $e$ in each term.
\begin{center}\begin{tabular}{ccccc}\toprule range of $e$ & $z_1$ & $z_2$ & $G'/e$ is below & $A'/e$ is above\\ \midrule
$(0,1/2]$ & $1.2$ & $2$ & $0.160$ & $0.346$\\
$[1/2,3/4]$ & $1$ & $1.6$ & $0.225$ & $0.379$\\
$[3/4,7/8]$ & $0.86$ & $1.45$ & $0.282$ & $0.399$\\
$[7/8,1)$ & $0.72$ & $1.26$ & $0.400$ & $0.404$\\ \bottomrule\end{tabular}\end{center}
The entries are finite sums of fractions. The script \texttt{prop22\_exact.py} recomputes them, and the numbers for $A$ and $L_1$, exactly.

\section*{Declarations}
\textbf{Author contributions.} T.K. is the sole author and is responsible for all parts of the work.
\textbf{Funding.} This research received no external funding.
\textbf{Competing interests.} The author declares no competing interests.
\textbf{Use of AI.} Claude Opus 5.5 and 5.6 (Anthropic) and Gemini 4 Hydrogen and Gemini Helium (Google) were used to assist with writing analysis code, developing the proofs, translation from Slovene and language editing; the author reviewed and verified all output and takes full responsibility for the content. The formalization in Lean was performed by Claude Opus; the author checked its statements, and Lean checked its proofs.

\end{document}